\documentclass[11pt,letterpaper]{article}
\usepackage[top=0.92in,bottom=0.92in,left=1.08in,right=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype,placeins}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=10pt]{caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{203247}
\definecolor{teal}{HTML}{00675E}
\definecolor{rust}{HTML}{96451D}
\definecolor{light}{HTML}{EAF3F2}
\definecolor{guide}{HTML}{83919A}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Induced trees in unions of shift graphs},pdfauthor={},pdfsubject={Proofs and People research draft}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\anc}{\operatorname{anc}}
\newcommand{\lbc}{\operatorname{lbc}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stage}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\headcoord}[1]{\textcolor{teal}{#1}}

\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Induced trees in unions of shift graphs\par}
\vspace{7pt}
{\small Proofs and People research draft \(\cdot\) 23 November 2026\par}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000044}{\underline{Proofs and People project P000044}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
For every finite tree \(T\) and integer \(q\ge1\), we give a proof that every graph of sufficiently large chromatic number which is a union of \(q\) subgraphs of shift graphs contains an induced \(T\). Edges may be deleted independently in every constituent. This answers Problems 1.13 and 1.14 in version 2 of the preprint of Adenwalla, Braunfeld, Hons, Sylvester and Zamaraev. For a single constituent a sufficient chromatic threshold is \(1+(|V(T)|-1)\rad(T)\). In the general case we find an induced graph on a rooted tree in which adjacency is determined by a set of at most \(q\) ancestor distances. Choosing equally spaced levels then gives the prescribed tree. We also deduce a chromatic bound for induced-\(T\)-free graphs of bounded local biclique cover number.
\end{abstract}

\section{The questions}

The shift graph \(\Sh(n)\) has the increasing pairs \((a,b)\), \(1\le a<b\le n\), as vertices. Its edges join \((a,b)\) to \((b,c)\) whenever \(a<b<c\). One can discard pairs, discard edges between the surviving pairs, or put several such graphs on the same vertex set. All three operations matter for induced trees. Deleting an edge may break a branch. Taking a union may add an edge between branches that were previously disjoint.

Adenwalla, Braunfeld, Hons, Sylvester and Zamaraev \cite[Problems 1.13 and 1.14]{ABHSZ} ask whether large chromatic number forces every fixed induced tree after arbitrary deletions in one shift graph, and whether the same holds for the union of two shift graphs when both constituents have large chromatic number. In their terminology a \emph{shift graph} is an induced subgraph of \(\Sh(n)\). We use \emph{subgraph of a shift graph} in its ordinary, edge-deletion sense.

\begin{theorem}\label{thm:main}
For every finite tree \(T\) and every \(q\ge1\), there is an integer \(C(T,q)\) with the following property. Suppose \(G=G_1\cup\cdots\cup G_q\), where each \(G_i\) is isomorphic to a subgraph of a shift graph. If \(\chi(G)\ge C(T,q)\), then \(G\) contains \(T\) as an induced subgraph.
\end{theorem}

The chromatic hypothesis is on the union. In particular, for the second question it suffices that even one constituent have chromatic number at least \(C(T,2)\). We allow the coordinate labellings for the different constituents to be unrelated. If they have different vertex sets, add any missing vertices as isolates with new labels. All graphs in this paper are finite, undirected and simple unless an orientation is specified. A graph is \(T\)-free if it has no \emph{induced} copy of \(T\).

\subsection*{From induced paths to induced trees}
Why should trees be the graphs one can force in this way? Erd\H{o}s constructed graphs with arbitrarily large girth and chromatic number \cite{Erdos}. Given any graph \(H\) containing a cycle, taking the girth larger than \(|V(H)|\) excludes \(H\) altogether while the clique number stays at most two. Gy\'arf\'as, in work on Ramsey covering-numbers \cite{Gyarfas75}, and independently Sumner \cite{Sumner}, proposed that forests are exactly the graphs for which exclusion as an induced subgraph bounds the chromatic number in terms of the clique number. The tree and forest versions are equivalent. Attaching a new vertex to one vertex of each component embeds any forest as an induced subgraph of a tree. Gy\'arf\'as \cite{Gyarfas87} and the survey of Scott and Seymour \cite[Section 3]{Survey} give the classical context.

Paths were an early success. In Gy\'arf\'as's argument a path is extended into a connected component of large chromatic number while earlier path vertices have no neighbours in that component \cite{Gyarfas75,Gyarfas87,Survey}. Branching introduces a second question: how can the proof keep two growing branches from seeing each other? Gy\'arf\'as, Szemer\'edi and Tuza settled the radius-two case for triangle-free graphs \cite{GST}. Kierstead and Penrice extended it to every bounded clique number \cite{KP}. Scott proved that every prescribed tree occurs \emph{up to subdivision} under the conjecture's chromatic hypotheses \cite{Scott}. Subdivision allows the distances between branching vertices to change.

Two recent approaches mark the distance to the general conjecture. Nguyen, Scott and Seymour force any prescribed rooted tree with every root-to-leaf path induced. They also use Ramsey thinning to control edges between different branches by their positions in a larger tree \cite[Theorems 1.2 and 3.1]{NSSpath}. On the quantitative side, their near-linear stable-set theorem gives \(\chi(G)=|V(G)|^{o(1)}\) for fixed excluded forest and bounded clique number \cite{NSSstable}. Bierbaumer and Buci\'c improve this, for \(\omega(G)\le k\), to \(C_{T,k}(\log |V(G)|)^{14k}\) \cite[Theorem 1]{BB}. The conjecture asks for a bound independent of the number of vertices.

\subsection*{Why shift graphs arise}
The shift graphs of Erd\H{o}s and Hajnal \cite{EH} give explicit triangle-free graphs with \(\chi(\Sh(n))=\lceil\log_2 n\rceil\) for \(n\ge2\) \cite{HE}. Sadhukhan shows, for example, that every \(K_{a,b}\)-free induced subgraph of a shift graph has chromatic number \(O(\log(a+b))\) \cite{Sadhukhan}. The adjacency of the original shift graphs is encoded by a single equality between two ordered pairs. This is the connection with \emph{set-defined} classes, where adjacency is specified by a Boolean rule on coordinate equalities. Adenwalla et al.\ identify unions of a bounded number of graphs admitting homomorphisms to shift graphs in a structural decomposition of these classes. They establish the Gy\'arf\'as--Sumner conclusion for nearly full set-defined classes \cite[Theorem 1.2 and Corollary 1.6]{ABHSZ}.

Their Lemma 6.5 already forces induced trees in shift graphs of large chromatic number when all shift edges on the retained vertices are present. Its proof goes to the underlying digraph of coordinate values, applies an oriented-tree theorem of Burr \cite{Burr}, and returns by taking a directed line graph. Figure~\ref{fig:one} illustrates their parent--child coordinate encoding. Our one-constituent proof builds this encoding along edges that actually survive. For a union, we go in a different direction: we iterate the directed line graph of an orientation of the \emph{given union}. This allows us to choose branches with a common adjacency pattern in all the representations at once. The method is related to the large-tree thinning of Nguyen, Scott and Seymour \cite{NSSpath}, and to the use of directed rooted trees by Davies and Yuditsky for intersection graphs of boxes \cite{DY}. The coordinate argument in Section~\ref{sec:mainproof} identifies which extra edges survive the thinning.

\section{Arbitrary deletions in one shift graph}\label{sec:single}

\begin{theorem}\label{thm:one}
Let \(T\) have \(t\ge2\) vertices and radius \(h\). Every subgraph \(G\) of a shift graph with \(\chi(G)\ge1+(t-1)h\) contains an induced \(T\).
\end{theorem}

\begin{proof}
Orient the surviving edges from \((a,b)\) to \((b,c)\). The second coordinate increases, so the orientation is acyclic. In reverse topological order, give each vertex the smallest positive integer absent from its outneighbours. The colouring is proper, and a vertex of colour \(j\) has an outneighbour of every colour \(1,\ldots,j-1\).

Root \(T\) at a centre, so all depths are at most \(h\). Map the root to a vertex of maximum colour. Process the other vertices in any parent-before-child order. Maintain two conditions: the images have distinct second coordinates, and a vertex at depth \(d\) has colour at least \(1+(h-d)(t-1)\).

Suppose the next child has parent \((a,b)\) of colour \(j\). Its parent has depth at most \(h-1\), so the \(t-1\) colours immediately below \(j\) are available. Choose one outneighbour of each of those colours. The resulting vertices \((b,c)\) have distinct values of \(c\). At most \(t-1\) vertices have been placed, one of whose second coordinates is \(b\). Every candidate has \(c>b\), so at most \(t-2\) candidates repeat a used second coordinate. Place the child at any remaining candidate. Its colour has fallen by at most \(t-1\), maintaining the second condition as well.

The first coordinate of each nonroot image is now the second coordinate of its unique parent. The root's first coordinate is smaller than all used second coordinates, by monotonicity along each root-to-vertex path. Hence the only possible shift adjacencies occur between parents and children. Each of these is an edge of \(G\) by construction.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
    dot/.style={circle,draw=ink,fill=white,minimum size=5.6mm,inner sep=.4pt,font=\small},
    pair/.style={draw=teal,rounded corners=2pt,fill=light,inner xsep=4pt,inner ysep=2pt,font=\small},
    arr/.style={->,draw=ink,line width=.65pt}]
\begin{scope}
\node[dot] (a) at (0,0){1}; \node[dot] (b) at (1.02,0){3};
\node[dot] (c) at (2.25,.5){5}; \node[dot] (d) at (2.25,-.65){7};
\node[dot] (e) at (3.42,.95){8}; \node[dot] (f) at (3.42,.15){9};
\foreach \u/\v in {a/b,b/c,b/d,c/e,c/f}{\draw[arr] (\u)--(\v);}
\node[font=\small,anchor=north] at (1.68,-.99){Coordinate digraph};
\end{scope}
\begin{scope}[shift={(5.2,0)}]
\node[pair] (p) at (0,0){$(1,3)$};
\node[pair] (q) at (1.46,.5){$(3,5)$}; \node[pair] (s) at (1.46,-.65){$(3,7)$};
\node[pair] (u) at (2.98,.95){$(5,8)$}; \node[pair] (v) at (2.98,.15){$(5,9)$};
\foreach \x/\y in {p/q,p/s,q/u,q/v}{\draw[arr] (\x)--(\y);}
\node[font=\small,anchor=north] at (1.52,-.99){Tree in the shift graph};
\end{scope}
\end{tikzpicture}
\caption{An arc on the left is a vertex on the right. Each arc has a distinct head. The arcs starting at that head are exactly its children. This is the encoding in \cite[Lemma 6.5]{ABHSZ}. The greedy construction realises it using surviving shift edges.}\label{fig:one}
\end{figure}

\section{Short paths with the same coordinate equalities}\label{sec:windows}

For each \(i\in[q]=\{1,\ldots,q\}\), give each vertex \(v\) an ordered pair
\((a_i(v),b_i(v))\) of distinct symbols. Vertices \(u,v\) \emph{meet in coordinate pair \(i\)} if
\[
 b_i(u)=a_i(v)\qquad\text{or}\qquad a_i(u)=b_i(v).
\]
For now each of the \(q\) maps \(v\mapsto(a_i(v),b_i(v))\) is injective, and every edge of \(G\) must meet in at least one pair. A meeting is only permission for an edge. The symbols need no linear order. The full meeting graph on all ordered pairs of distinct symbols is also called the \emph{symmetric shift graph} \cite[Section 3]{ST}. These assumptions include the graphs of Theorem~\ref{thm:main}.

Write \(\B(b,H)\) for the rooted tree of height \(H\) in which each nonleaf has \(b\) children and all leaves have depth \(H\). A subtree obtained by thinning its branches retains the root and selected \emph{immediate} children at each step. If \(v\) has depth at least \(s\), its ancestor \(s\) edges above it is \(\anc_s(v)\). Our main intermediate result describes an \emph{induced graph} on \(\B(b,L)\).

\begin{proposition}\label{prop:distance}
Fix \(q,L\ge1\) and \(b\ge2\). For sufficiently large \(\chi(G)\) under the preceding assumptions, there are distinct vertices of \(G\) indexed by \(\B(b,L)\) and a set \(E\subseteq[L]\) with \(1\in E\) and \(|E|\le q\) such that two indexed vertices are adjacent precisely when one is the ancestor of the other at a distance in \(E\).
\end{proposition}

For example, \(E=\{1,2\}\) permits every grandparent--grandchild edge and forbids every edge between cousins. Knowing that an edge at distance two occurs \emph{everywhere} is as important as knowing which edges are forbidden. We first arrange this uniformity along branches.

\begin{lemma}\label{lem:window}
Fix \(q,L,B,H\ge1\). For sufficiently large \(\chi(G)\) there is a (possibly noninduced) copy of \(\B(B,H)\) in \(G\) with the following property. For each \(s\in[L]\), the actual adjacency of \(u=\anc_s(v)\) and \(v\), and all \(2q\) truth values
\[
 a_i(u)=b_i(v), \qquad b_i(u)=a_i(v) \qquad (i\in[q])
\]
depend only on \(s\). This assertion applies to arbitrary pair labels, even before using injectivity.
\end{lemma}

\begin{proof}
Orient \(G\) acyclically to give a digraph \(D\), for example by directing edges forward in a vertex ordering. For a digraph \(A\), let \(\delta A\) have the arcs of \(A\) as vertices, with a transition \(xy\to yz\) for each consecutive pair of arcs. Write \(\chi(A)\) for the chromatic number of the underlying undirected graph. The arc-colouring inequality of Harner and Entringer \cite{HE}, also \cite[Lemma 2.21]{HN}, gives
\begin{equation}\label{eq:arc}
\chi(A)\le 2^{\chi(\delta A)}.
\end{equation}
Indeed, properly colour \(\delta A\) and assign to each \(x\in V(A)\) the set of colours used on arcs leaving \(x\). For an arc \(xy\), its colour belongs to the set at \(x\) and is absent at \(y\).

The vertices of \(\delta^L D\) are directed paths \((x_0,\ldots,x_L)\) of length \(L\): a transition drops \(x_0\) and appends an outneighbour of \(x_L\). Iteration gives directed walks in general, and acyclicity makes these walks paths here. Assign each path a finite record. For each \(s\in[L]\), record the actual edge bit and the \(2q\) equality bits of the ordered pair \((x_{L-s},x_L)\). There are at most \(2^{(2q+1)L}\) possible records. By iterating \eqref{eq:arc}, \(\chi(\delta^L D)\) can be made arbitrarily large. Since one may colour different record classes with disjoint palettes, one record class \(W\) induces a graph of arbitrarily large chromatic number as \(\chi(G)\) grows.

Let \(N=|V(\B(B,H))|\), and require \(\chi(W)\ge 1+HN\). Greedily colour the acyclic digraph induced by \(W\) in reverse topological order as in Theorem~\ref{thm:one}. Start at a path of maximum colour and build the rooted tree one child at a time. At a parent path of colour \(j\), use one successor in each of the \(N\) colours immediately below \(j\). Distinct successors of a fixed path have distinct \emph{terminal vertices in \(G\)}, because only the appended vertex can vary. Fewer than \(N\) terminal vertices have already been used. Choose a successor with a fresh terminal vertex. The available colour decreases by at most \(N\) at each step along a branch, so the construction reaches height \(H\).

Project every chosen path to its terminal vertex. This projection is injective on the chosen tree, and transitions project to actual edges of \(G\). As in Figure~\ref{fig:window}, after \(s\le L\) transitions down a branch, the terminal vertex of the ancestor is still present, exactly \(s\) positions before the end of the descendant's path. Thus \emph{the descendant's own record} gives every promised bit for that pair. All chosen paths belong to \(W\).
\end{proof}

The related oriented-tree embedding theorem of Addario-Berry, Havet, Linhares Sales, Reed and Thomass\'e guarantees an ordinary copy of every \(n\)-vertex oriented tree in an acyclic \(n\)-chromatic digraph \cite{AHLRT}. In Lemma~\ref{lem:window}, the extra requirement is injectivity \emph{after projecting the paths} back to \(G\). Choosing from a block of lower colours pays for that constraint.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,box/.style={draw=guide,rounded corners=2pt,inner sep=4pt},
arr/.style={->,draw=ink,line width=.65pt}]
\node[box] (r) at (0,0){$(u,v,\headcoord{w})$};
\node[box] (x) at (2.85,.55){$(v,w,\headcoord{x})$};
\node[box] (y) at (2.85,-.58){$(v,w,\headcoord{y})$};
\node[box] (z) at (5.7,.55){$(w,x,\headcoord{z})$};
\draw[arr] (r)--(x); \draw[arr] (r)--(y); \draw[arr] (x)--(z);
\end{tikzpicture}
\caption{A branch in the path digraph for \(L=2\). The projected vertices are the final entries \(w,x,y,z\). The record at \((w,x,z)\) tests \(x,z\) at distance one and \(w,z\) at distance two. It gives no information about \(y,z\), which lie on different branches.}\label{fig:window}
\end{figure}

\section{Eliminating edges between branches}\label{sec:mainproof}

For a set \(J\) of coordinate pairs, call a subtree \emph{clean for \(J\)} if in each \(i\in J\) the set of all first coordinates on the subtree is disjoint from the set of all second coordinates there. Coordinates of the same kind may repeat. The following elementary lemma will be used for the pairs which have no meetings along a branch.

\begin{lemma}\label{lem:branch}
Given \(b\ge2\), \(h\ge0\) and \(q\ge1\), there is a branching number \(M=M(b,h,q)\) with the following property. Suppose the vertices of \(\B(M,h)\) carry at most \(q\) pairs of labels, with unequal entries at each vertex. If every root-to-leaf path is clean for these pairs, then the tree has a root-preserving \(\B(b,h)\), retaining immediate children, that is clean for all the pairs together.
\end{lemma}

\begin{proof}
The case \(h=0\) follows from unequal entries. For \(h\ge1\), first require \(M\ge M(b,h-1,q)\). Obtain a clean copy of \(\B(b,h-1)\) below each child of the root. Identify the positions in all these copies with the same finite ordered tree \(P\), and linearly order the branches.

Colour each pair of branches \(i<j\). Give it colour zero when there is no cross-branch meeting in any of the label pairs. Otherwise choose one witnessing equality and record its label-pair index, direction, and positions \(p\in P\) in branch \(i\) and \(p'\in P\) in branch \(j\). This requires at most \(1+2q|V(P)|^2\) colours. The finite Ramsey theorem \cite{Ramsey} supplies, for large enough \(M\), a homogeneous set of at least \(\max\{3,b\}\) branches.

Suppose its common colour specifies \(a(p_i)=b(p'_j)\), where \(a,b\) now denote the entries in the one recorded label pair, and subscripts specify branches. Using three branches \(i<j<k\) gives
\[
  a(p_j)=b(p'_k)=a(p_i)=b(p'_j).
\]
This is an equality inside branch \(j\), contradicting its cleanliness, including when \(p=p'\). The opposite direction is identical on exchanging \(a,b\). The common colour must therefore be zero. Keep any \(b\) branches. The root introduces no meeting since it is comparable with every retained vertex.
\end{proof}

There is also a short averaging proof of the induction step. Independently for each label pair, randomly colour each of its symbols red or blue with equal probabilities. Keep a clean branch copy when every first entry is red and every second entry is blue in each pair. Its probability of being kept is at least \(2^{-2q|V(P)|}\), since it prescribes colours on at most \(2q|V(P)|\) symbols without conflict. Thus \(b\,2^{2q|V(P)|}\) available branch copies suffice to keep \(b\) at once, whether or not their events are independent. No two retained copies meet. This is the directed-cut description of independent sets in symmetric shift graphs \cite[Section 3]{ST}, applied to entire child subtrees.

\begin{proof}[Proof of Proposition~\ref{prop:distance}]
Let \(M=M(b,L,q)\) from Lemma~\ref{lem:branch}, enlarged to at least \(b\). Put \(N'=|V(\B(M,2L))|\) and choose \(B>(q+1)N'\). Apply Lemma~\ref{lem:window} with branching \(B\) and height \(3L\). We use its rooted tree as an index set, allowing the actual extra edges of \(G\) throughout.

\stage{A coordinate inherited from an ancestor.}
For each index \(i\) for which some cross-coordinate equality is recorded at some distance \(s\in[L]\), choose one such equality and set \(s_i=s\). Write \(I_i\) for the entry at the descendant and \(F_i\) for the opposite entry at the ancestor. The common record gives
\begin{equation}\label{eq:inherited}
 I_i(v)=F_i\bigl(\anc_{s_i}(v)\bigr)
\end{equation}
for every \(v\) at depth at least \(s_i\). No uniqueness of the initial choice of \(s_i\) is assumed.

Choose one vertex at depth \(L\). Starting there, retain a copy \(U\) of \(\B(M,2L)\) such that for each index with a chosen \(s_i\), the values \(F_i(v)\), \(v\in V(U)\), are all distinct. To do this, add vertices in parent-before-child order. Candidate children of the same parent have the same \(s_i\)-th ancestor, since \(s_i\ge1\). They share \(I_i\) by \eqref{eq:inherited}. Injectivity of \(v\mapsto(a_i(v),b_i(v))\) now makes their \(F_i\)-values pairwise distinct. Each previously chosen vertex rules out at most one candidate per index. Even if one also discards every already selected child, at most \((q+1)N'\) candidates are forbidden. The choice of \(B\) suffices at every step.

Choose a vertex at depth \(L\) within \(U\), hence at depth \(2L\) in the original tree. Keep the height-\(L\) subtree \(V_0\) of \(U\) below and including it. For any \(y\in V_0\), its \(s_i\)-th ancestor in the original tree belongs to \(U\), even if it lies above \(V_0\) (Figure~\ref{fig:buffer}). Thus, for \(x,y\in V_0\), injectivity of the retained \(F_i\)-values on \emph{all of \(U\)} gives
\begin{equation}\label{eq:iff}
 F_i(x)=I_i(y)\quad\Longleftrightarrow\quad x=\anc_{s_i}(y).
\end{equation}
A meeting in such a pair is possible only at its chosen ancestor distance. The first block of \(L\) levels ensures that every candidate has a defined ancestor. The next block keeps all ancestors needed for \eqref{eq:iff} inside the region of distinct values.

\stage{The remaining coordinate pairs.}
In any index without a chosen distance there is no recorded equality at any distance \(1,\ldots,L\). All comparable vertices of \(V_0\) are within this distance range. Each root-to-leaf path of \(V_0\) is therefore clean for these remaining pairs, with the single-vertex condition supplied by \(a_i(v)\ne b_i(v)\). Apply Lemma~\ref{lem:branch} to keep a copy of \(\B(b,L)\) clean for them all. If no indices remain, simply choose \(b\) children wherever necessary. In either case all parent-child relations and distances are preserved.

\stage{Reading the actual graph.}
Every actual edge must meet in some index. On our final tree the only possibilities are the ancestor distances \(s_i\) of \eqref{eq:iff}. Let \(E\) consist of the distances in \([L]\) at which the \emph{actual edge bit} of the common record is one. All ancestor pairs at such a distance are edges; all other pairs are nonedges. Every distance in \([L]\) is realised in the tree, so \(E\subseteq\{s_i:i\text{ has a chosen distance}\}\). This gives \(|E|\le q\), and \(1\in E\) because each retained parent-child edge was an edge used to grow the tree in \(G\).
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,tag/.style={font=\small},brace/.style={line width=.8pt}]
\draw[draw=guide,line width=1pt] (0,0)--(9.75,0);
\foreach \x/\lab in {0/0,3.25/L,6.5/2L,9.75/3L} {
  \draw[draw=ink] (\x,-.09)--(\x,.09);
  \node[tag,anchor=north] at (\x,-.11){$\lab$};
}
\draw[brace,draw=teal] (3.25,.25)--(3.25,.4)--(9.75,.4)--(9.75,.25);
\node[tag,anchor=south,text=teal] at (6.5,.44){$F_i$ distinct on the entire retained tree $U$};
\draw[brace,draw=rust] (6.5,-.57)--(6.5,-.72)--(9.75,-.72)--(9.75,-.57);
\node[tag,anchor=north,text=rust] at (8.125,-.76){Final subtree $V_0$};
\draw[-{Stealth},line width=.75pt,draw=ink] (6.95,.02) to[bend right=34] (5.35,.02);
\fill[ink] (6.95,0) circle (1.45pt);
\end{tikzpicture}
\caption{Depths in the original tree. A vertex near the top of \(V_0\) can inherit its coordinate from above \(V_0\) (arrow). That ancestor still lies in \(U\), so its free value cannot equal the free value of a different retained vertex.}\label{fig:buffer}
\end{figure}

\section{Selecting the induced tree}\label{sec:spacing}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The one-vertex tree is immediate. For every other \(T\), take
\[
 r=\max\{2,\rad(T)\},\qquad L=r^q,\qquad b=\max\{2,\Delta(T)\}.
\]
Use Proposition~\ref{prop:distance} in the injective shift representations of the \(G_i\). Starting at \(s=1\in E\), replace \(s\) by \(js\) whenever \(2\le j\le r\) and \(js\in E\). Each replacement strictly increases \(s\) inside \(E\). There are at most \(q-1\) replacements, and no replacement multiplies \(s\) by more than \(r\). The final value satisfies
\[
 s\in E,\qquad rs\le r^q=L,\qquad
 E\cap\{2s,3s,\ldots,rs\}=\varnothing.
\]
The middle inequality ensures that \emph{all} the distances tested in the last condition are within the height covered by the proposition.

Root \(T\) at a centre and put its root at the root of \(\B(b,L)\), as illustrated in Figure~\ref{fig:levels}. At a vertex already placed, assign its children to descendants exactly \(s\) levels lower, using distinct immediate-child branches for different children. This is possible because \(b\ge\Delta(T)\) and the largest required depth is at most \(rs\). Tree edges have distance \(s\) and are present. Other comparable pairs have distance \(js\) with \(2\le j\le r\), and those distances are absent from \(E\). Incomparable vertices of \(T\) go to incomparable vertices of \(\B(b,L)\), which have no edge between them. These three cases account for every pair of selected vertices.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.04cm,y=.62cm,>=Stealth,
  old/.style={circle,draw=guide,fill=white,inner sep=0pt,minimum size=2.9mm},
  keep/.style={circle,draw=teal,fill=teal,inner sep=0pt,minimum size=3.5mm},
  trunk/.style={draw=guide,line width=.7pt},
  jump/.style={draw=teal,line width=1.05pt}]
\begin{scope}
\foreach \nm/\x/\y in {a/0/0,b/-1/-2,c/1/-2,d/-1.75/-4,e/-.35/-4,f/1.55/-4}
  \node[keep] (\nm) at (\x,\y){};
\foreach \nm/\x/\y in {i/-.58/-1,j/.58/-1,k/-1.47/-3,l/-.66/-3,m/1.32/-3}
  \node[old] (\nm) at (\x,\y){};
\foreach \u/\v in {a/i,i/b,a/j,j/c,b/k,k/d,b/l,l/e,c/m,m/f}
  \draw[trunk] (\u)--(\v);
\node[font=\small] at (0,-4.8){Index tree};
\end{scope}
\begin{scope}[shift={(5.35cm,0)}]
\foreach \nm/\x/\y in {A/0/0,B/-1/-2,C/1/-2,D/-1.75/-4,E/-.35/-4,F/1.55/-4}
  \node[keep] (\nm) at (\x,\y){};
\foreach \u/\v in {A/B,A/C,B/D,B/E,C/F}
  \draw[jump] (\u)--(\v);
\node[font=\small] at (0,-4.8){Induced graph};
\end{scope}
\end{tikzpicture}
\caption{Suppose \(E=\{1,2\}\) and the target has height two. Using every second level turns grandparent--grandchild edges into target edges. A potential chord from the root to a bottom vertex would have distance four. A chord between branches would join incomparable vertices. Neither is allowed. Only the branches needed for the example are drawn.}\label{fig:levels}
\end{figure}

\FloatBarrier
\section{A consequence for local biclique covers}\label{sec:biclique}

A biclique cover is a collection of complete bipartite subgraphs whose edges together cover \(E(G)\). The \emph{local biclique cover number} \(\lbc(G)\) is the minimum, over all such covers, of the largest number of cover members containing one vertex \cite{Pinto}. The members may overlap, and edges inside a side in the ambient graph are allowed. Shift graphs illustrate why this parameter is relevant. In \(\Sh(n)\), for each pivot \(x\), all pairs ending at \(x\) are adjacent to all pairs beginning at \(x\). These bicliques cover every edge and each vertex belongs to at most two of them, even though the chromatic number is unbounded as \(n\) grows.

\begin{corollary}\label{cor:local}
For every tree \(T\) and \(d\ge1\) there is a constant \(K(T,d)\) such that every \(T\)-free graph with \(\lbc(G)\le d\) has chromatic number at most \(K(T,d)\).
\end{corollary}

The issue is that a biclique may use the same identifier at many vertices. The following observation isolates the precise hypothesis allowing us to remove this multiplicity. For a labelling \(v\mapsto(a_i(v),b_i(v))\), its \emph{full meeting graph} has every edge permitted by a cross-coordinate equality.

\begin{lemma}\label{lem:twins}
Fix \(T,q\). Suppose \(G\) is a union of \(q\) graphs \(H_i\) on the same vertex set, each contained in its meeting graph for a pair labelling with unequal entries. For each index assume either that its pair map is injective or that \(H_i\) is the full meeting graph. Then the chromatic number of a \(T\)-free \(G\) is bounded in terms of \(T,q\).
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:distance} and the proof of Theorem~\ref{thm:main}, there is a bound \(K_0\ge2\) for the all-injective case, including labels with no ordering on their symbols. Let \(p\) count the indices being treated as full, with injectivity required at all remaining indices. We prove the bound \(K_p=K_{p-1}^2\) for \(p\ge1\).

Choose a full index \(j\). Vertices with the same pair in this index are independent in \(H_j\), since the entries of the pair differ. They have identical neighbourhoods in \(H_j\), since every permitted edge is present. Choose a set \(S\) with one representative of each pair. The map sending each vertex to its representative is a homomorphism \(H_j\to H_j[S]\), so \(\chi(H_j)=\chi(H_j[S])\). On \(S\), the \(j\)-th map is injective, all other assumptions survive, and \(G[S]\) is \(T\)-free. The induction hypothesis gives \(\chi(H_j)\le\chi(G[S])\le K_{p-1}\).

Partition \(V(G)\) into at most \(K_{p-1}\) independent sets of \(H_j\). Within any one part, \(H_j\) supplies no edge and can be represented by assigning fresh, private pairs. Apply the induction hypothesis again, now to the graph that \(G\) induces on that part. It is \(K_{p-1}\)-colourable. Using different palettes on different parts gives the desired bound. Only \(H_j\)-twins were identified in this argument; no identification in the union \(G\) is needed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:local}]
Give every cover member an identifier and designate its sides left and right. At \(v\), list the identifiers in which \(v\) occurs on the left as \(A_1(v),\ldots,A_d(v)\), and similarly on the right as \(B_1(v),\ldots,B_d(v)\), padding both lists to length \(d\). Use a new symbol, different from every identifier and all other padding symbols, for each missing entry. For each ordered pair of positions \(i,j\in[d]\), give \(v\) the label \((A_i(v),B_j(v))\). Its two entries are unequal since the sides of an individual biclique are disjoint.

A cross equality \(A_i(u)=B_j(v)\) places \(u\) and \(v\) on opposite sides of that cover member, and so guarantees \(uv\in E(G)\). Conversely every edge is covered and hence gives such an equality for some two positions, in one order or the other. Thus \(G\) is exactly the union of the \(d^2\) full meeting graphs. Apply Lemma~\ref{lem:twins}.
\end{proof}

\subsection*{Scope of the result}
Bounding local biclique cover number allows arbitrarily large individual bicliques. Another established theorem controls \(T\)-free graphs by \emph{excluding} a large biclique as a subgraph: Scott, Seymour and Spirkl even bound their average degree by a polynomial in the excluded biclique size \cite{SSS}. Corollary~\ref{cor:local} instead controls how many members of a cover must pass through one vertex. In particular, a bounded-clique, \(T\)-free sequence along which \(\chi\to\infty\) would have to satisfy \(\lbc\to\infty\).

Injectivity enters the main argument when siblings with one common entry need distinct other entries. A homomorphism to a shift graph by itself offers no such guarantee. For example, send an increasing triple \((a,b,c)\) in the three-dimensional shift graph to \((a,b)\). Adjacent triples in the forward direction overlap in two entries, so all forward neighbours \((b,c,d)\) of a given triple get exactly the same pair \((b,c)\). These three-dimensional shift graphs nevertheless have unbounded chromatic number by \eqref{eq:arc}. This example pinpoints a limitation of using an arbitrary given homomorphism. The theorem settles the two shift-graph questions and leaves the unrestricted Gy\'arf\'as--Sumner conjecture open.

\medskip
\noindent\textit{Origin of the draft.} The problem was proposed for exploration by the submitter. OpenAI's ChatGPT/Codex generated the proposed arguments, exposition and diagrams. This draft is offered for independent mathematical and bibliographic review through Proofs and People. The proofs are combinatorial and use no computational enumeration or certificate.

\end{document}